%% file: main.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=0.93in]{geometry}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\newtheorem{theorem}{Theorem}
\title{A uniform half-moment transition for critical elephant-walk cover and exit times}
\author{Zackary Loevseth\\Independent research}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study the elephant random walk as the repeat probability approaches
three quarters and the moment order approaches one half, with neither
approach restricted by a relative rate or fixed sign. For the cover
of a cycle of length \(L\) and first exit at distance \(L\), we obtain
an additive \(o(1)\) expansion of the moment at the common normalized
scale \(\sqrt B\), where \(B\) is the endpoint variance scale. A
uniform estimate on the difference between survival and an endpoint
threshold test controls the short-time singularity. The resulting
leading equivalent is \(\phi_0\log B(1-e^{-z})/z\), including
unbounded and oscillating transition parameters \(z\). A common
parameter-dependent endpoint term cancels from the scaled difference
of the two moments, leaving a strictly positive finite constant.
This addresses the moving-order problem in Shmalo's supplement at
additive precision; the earlier cover mean, first correction and
fixed-window results are prior work, and the finer fixed-order
remainder is not asserted here.
\end{abstract}

\section{Setting and results}
Shmalo's recent main paper\cite{shmalo} derives critical cover and
exit asymptotics, including the critical cover mean constant
(Corollary 1.2), and finite-window cover--exit and half-moment
formulas (Theorems 5.1 and 6.1). Its supplement\cite{supplement}
gives the first common correction \(-L^2/(2\log L)\) (Theorem 1.1),
fixed positive-time survival and fixed above-half moments for
arbitrary parameters approaching criticality (Theorem 2.1), and
higher-order fixed-moment expansions (Theorem 3.1). Problem 3 on
p.~36 of the supplement asks for a uniform replacement when the
moment order also tends to one half. It specifically suggests
endpoint subtraction. This is not Problem 3 of the original article.
We keep the varying endpoint law at additive precision. In particular
we do not claim the supplement's finer \(o(1/\min(A,B))\) remainder
when the order varies. The Brownian embedding, reversed-path
representation, local smoothing and endpoint strategy are prior
ingredients, adapted below with the estimates needed for this limit.
The recent studies of Qin\cite{qin} and Mohamed\cite{mohamed}
concern cover asymptotics and the exit threshold, respectively.

Let \(L\) be a positive integer tending to infinity. The walk starts at
\(S_0=0\); the first increment is fair. Each later increment copies a
uniformly chosen earlier increment with probability \(p=p_L\), and
reverses it otherwise. The parameter remains constant within each
walk. Take arbitrary sequences \(p_L\to3/4\) and \(s=s_L>0\),
\(s_L\to1/2\), possibly oscillating. For sufficiently large \(L\),
\(a=2p-1>0\). Set
\[
 n=L^2,\quad \sigma=2a-1,\quad
 A_j=\int_1^j v^{-2a}\,dv,\quad A=A_n,
\]
\[
 B=n^\sigma A=\int_0^{\log n}e^{\sigma u}\,du,\qquad
 \nu=s/a,\qquad z=(\nu-1)\log B/2.
\]
Both \(A\) and \(B\) tend to infinity and are \(n^{o(1)}\), by
restriction to fixed intervals for the lower bound and
\((\log n)n^{|\sigma|}\) for the upper bound. The identity
\(1/A-1/B=\sigma\) includes \(\sigma=0\).

For cover, \(T\) is the first time the lifted range reaches \(L-1\),
equivalent to visiting every residue modulo \(L\) because the walk is
nearest neighbor. For exit, \(T\) is the first time \(|S_T|=L\).
The endpoint \(S_n\) below is the position of the unrestricted walk,
continued to time \(n\) even if it has stopped earlier. Let
\(\Phi\) be diameter for cover or radius (maximum absolute value) for
exit. For standard Brownian motion \(W\), define
\begin{align*}
 F_x^\Phi&=\Phi(\{0\}\cup\{e^{-u/2}(x+W_u):u\ge0\}),\\
 H_\Phi(t)&=\int_{\mathbb R}\mathbb P(\sqrt t F_x^\Phi<1)\,dx,\\
 R_\Phi&=\frac12\int_0^\infty
 [H_\Phi(t)-2t^{-1/2}{\mathrm{1}}_{t\le1}]t^{-1/2}\,dt.
\end{align*}
We omit the superscript on \(F_x\) where the rule is fixed. Let
\(\phi\) be the standard normal density, \(\phi_0=\phi(0)\), and
\(q_\nu(x)=\min(1,|x|^{-\nu})\), with \(q_\nu(0)=1\).

\begin{theorem}
For every pair of sequences just specified, under either stopping rule,
\begin{equation}\tag{1}
 \sqrt B\,\mathbb E[(T/n)^s]
 =\sqrt B\,\mathbb E[q_\nu(S_n/L)]+\phi_0R_\Phi+o(1).
\end{equation}
The defining integral for \(R_\Phi\) is absolutely convergent, and
\begin{equation}\tag{2}
 \sqrt B\,\mathbb E[(T/n)^s]\sim
 \phi_0\log B\,\frac{1-e^{-z}}{z},
\end{equation}
where the fraction has continuous value 1 at zero.
For \(\sigma\le0\) let \(g_\sigma=\phi\). For \(\sigma>0\) use the
continuous density of \(\sqrt\sigma\lim_{j\to\infty}j^{-a}S_j\)
with the parameter held fixed in that limit. Define
\begin{align*}
 D_\nu(B)&=\int_1^{\sqrt B}x^{-\nu}\,dx,\\
 Q_{\sigma,\nu}&=2\int_0^\infty y^{-\nu}
 [g_\sigma(y)-g_\sigma(0){\mathrm{1}}_{y\le1}]\,dy .
\end{align*}
Then
\begin{equation}\tag{3}
 \sqrt B\,\mathbb E[(T/n)^s]=
 2g_\sigma(0)(1+D_\nu(B))+e^{-z}Q_{\sigma,\nu}+\phi_0R_\Phi+o(1).
\end{equation}
Here \(Q_{\sigma,\nu}\to\phi_0(\log 2-\gamma_E)\), with
Euler's constant \(\gamma_E\). Equation (3) retains the actual
coefficients, not simply their limits. In particular
\[
 \lim\sqrt B\,\mathbb E[(T_{\rm ex}/n)^s-(T_{\rm cov}/n)^s]
 =\phi_0(R_{\rm rad}-R_{\rm diam})>0.
\]
\end{theorem}

\input{proof.tex}

\section{Fixed-window overlap and finite checks}
For clarity, write \(\ell=\log L\), \(\theta_L=\sigma\ell\to\theta\in\mathbb R\),
\(v_\theta=(e^{2\theta}-1)/\theta\) (\(v_0=2\)) and
\(d_\theta=\phi_0/\sqrt{v_\theta}\). Then \(B=\ell v_{\theta_L}\).
At \(s=1/2\), \(\nu=1/(1+\sigma)\), \(z=O((\log\ell)/\ell)\),
\(2D_\nu(B)=\log B+O((\log\ell)^2/\ell)\), and
\((g_\sigma(0)-\phi_0)\log B=o(1)\). From (3),
\[
 \sqrt\ell\,\mathbb E[(T/n)^{1/2}]
 =d_{\theta_L}\log\ell+
 d_\theta[2+\log(2v_\theta)-\gamma_E+R_\Phi]+o(1).
\]
This agrees with the earlier fixed-window formula\cite[Eq. (26)]{shmalo};
keeping \(\theta_L\) in the coefficient of \(\log\ell\) avoids
assuming a convergence rate. In contrast, when \(z\) is unbounded
negative the factor \(e^{-z}\) in (3) may magnify a vanishing error in
\(Q_{\sigma,\nu}\); when \(B\) greatly exceeds \(A\), replacing
\(g_\sigma(0)\) by \(\phi_0\) may alter the additive constant.
Neither replacement is made in (3).

The proof requires no finite numerical limit. The original finite
checks use \(L=2,3,4\), \(p=7/10,3/4,4/5\), and
\(s=2/5,1/2,3/5\), both stopping rules. Two exact methods agree on
survival probabilities and unrestricted endpoint masses: a recurrence
of position and both extrema, and direct enumeration of increment
histories with their probabilities. Integer-power certificates give
54 intervals for the signed difference
\[
 \mathbb E[\min(1,T/n)^s]-\mathbb E[q_\nu(S_n/L)].
\]
These exclude the upper tail and the factor \(\sqrt B\) by design.
A separately archived model-based independent review reproduced these
intervals by a different recurrence on confining intervals and direct
sign histories, with nested 112-bit enclosures. The reviewer also
extended the recurrence to horizon 512 and enclosed the missing tail
using the conditional residual mean bound and concavity. The 54 full
scaled differences and 27 positive gaps have outward-rounded intervals;
the largest reported width is \(1.111\cdot10^{-18}\). At exactly
\(p=3/4,s=1/2\), the reported rounded scaled differences are:
\begin{center}
\begin{tabular}{rrrr}
\toprule
\(L\)&Cover&Exit&Exit minus cover\\ \midrule
2&$-0.340345085$&$0.035305849$&$0.375650934$\\
3&$-0.322660042$&$0.028468849$&$0.351128891$\\
4&$-0.315191162$&$0.018552774$&$0.333743936$\\ \bottomrule
\end{tabular}
\end{center}
These are finite convention and subtraction checks, not estimates of
the limiting constants or proofs of asymptotic convergence. No heavy
computation was performed during this manuscript's assembly.

\section*{Scope and disclosure}
The mathematical claims are the joint moving-order half-moment
transition and strict difference, at the stated additive precision.
The earlier critical mean and first correction are not claimed as new.
A targeted dated literature screen did not identify the same joint
statement; this does not establish priority. The cited supplement is a
public draft; peer-review status is not established. The mathematical argument and finite checks were developed with an
AI-assisted workflow, including mathematical exploration, argument
preparation, exact computations, a separately conducted model-based
mathematical audit and independent reconstruction of the finite checks.
AI tools also assisted manuscript preparation. No human journal peer
review is claimed.

A separate Lean companion verifies 20 statements using Lean 4.37.0-rc1
and Mathlib, with only the standard axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. It formalizes the
real power-integral identities for $A$, $B$ and $D_\nu(B)$, the
positivity and reciprocal identity of the scales including at
$\sigma=0$, and their divergence as $n\to\infty$, $\sigma\to0$.
It proves the exact transition expression with its assigned value at
$z=0$, divergence of $D_\nu(B)$ and $e^{-z}/D_\nu(B)\to0$ for arbitrary
$B\to\infty$, $\nu\to1$, and the conditional implication from
(3), the coefficient limits and an additive $o(1)$ error to (2).
These are real-analysis components, not formal verification of the
stochastic expansion (1) or (3), the Brownian embedding, local density
and survival comparisons, tail bounds, strict limiting gap, or the
finite numerical certificates. The continuity of the transition
factor at zero is not separately formalized.

\end{document}

%% file: proof.tex
\section{Martingale estimates and a local
bound}\label{martingale-estimates-and-a-local-bound}

We detail a weaker version of the density estimate in
Shmalo\cite[Appendix A]{supplement}. The coupling is the Brownian exit
embedding used by Fang\cite{fang} and Qin\cite{qin}. The difference
recursion is due to Trinas and Valle\cite{trinas}. Throughout, constants
may change from line to line. Take \(|\sigma|\le1/2000\) eventually.
Given the history through j, the next sign has mean \(\mu_j=aS_j/j\).
Put \[
 d_j=\Gamma(j)/\Gamma(j+a),\qquad Y_j=d_j S_j\quad(j\ge1).
\] Since \(d_{j+1}(1+a/j)=d_j\), the martingale increment is
\(d_{j+1}(X_{j+1}-\mu_j)\). Uniform Stirling estimates give
\(d_j=j^{-a}(1+O(1/j))\). Orthogonality and integral comparison give \[
 \mathbb E Y_j^2\le C(1+A_j),\qquad
 \sum_{k<i\le j}d_i^2=A_j-A_k+O(k^{-2a}).
\]

Given the first k steps, one can generate the rest from an independent
Brownian motion Z. Starting at clock 0, at each step i wait until its
increment exits \((-d_i(1+\mu_{i-1}),d_i(1-\mu_{i-1}))\). The upper exit
probability is \((1+\mu_{i-1})/2\). Take the sign according to the exit.
If \(D_j\) is elapsed clock time, \(Y_j=Y_k+Z(D_j)\). By stopping Z and
its square minus time and using the strong Markov property, the
conditional mean wait is \(d_i^2(1-\mu_{i-1}^2)\). The conditional
second moment is at most \(Cd_i^4\) by comparison with exit from
\((-2d_i,2d_i)\) and Brownian scaling. Exit from \((-2,2)\) has a
geometric tail at integer times since a displacement greater than 4
forces exit. This justifies the stopping calculations by truncation.

For \(V_j=\sum_{k<i\le j}d_i^2\) and \(0<h<1\), uniformly in the
deterministic last step J, \[
 \mathbb P\{\max_{k\le j\le J}|D_j-V_j|>h\}
 \le Ck^{-4/5}(h^{-2}+h^{-1}).                                    \tag{4}
\] Indeed \(\sum_{i>k}d_i^4\le C k^{-4/5}\). The bias has fixed sign and
its expected absolute sum is at most
\(C\sum_{i>k}(1+A_i)/i^2\le Ck^{-4/5}\), using \(d_i\le d_{i-1}\) and
\(A_i\le i^{|\sigma|}\log i\). Apply Doob's square inequality to the
centered waits and Markov's inequality to the bias. On a deterministic
horizon H, Brownian oscillations at distances at most h exceed b with
probability bounded by \(C(1+H/h)\exp(-c b^2/h)\), by overlapping
intervals of length \(2h\) and reflection.

We will use the following estimate. Add independent uniform noise on
\([-d_J,d_J)\) to \(Y_J\), and divide by \(\sqrt{A_J}\). Its density
\(f_J\) satisfies \[
 \|f_J-\phi\|_\infty\le C A_J^{-1/2}.                              \tag{5}
\] This holds as \(J\to\infty,\ a\to1/2\) and more generally for
\(|\sigma|\le1/2000\), \(P=A_J\) sufficiently large and
\(J\ge2\lceil P^{100}\rceil\). The latter conditions hold along the
indicated joint limit since \(A_J=J^{o(1)}\).

Here are the details. Set \(k=\lceil P^{100}\rceil\). Then
\(1+A_k\le C P^{1/10}\). In (4) use \(h=P^{-18}\). Since
\(V_J=P+O(P^{1/10})\), the oscillation estimate yields a coupling of
\(Y_J\) to \(Y_k+Z(V_J)\) within \(P^{-7}\) except with probability
\(O(P^{-20})\). The latter variable has a normal mixture density,
bounded by \(CP^{-1/2}\) with derivative at most \(CP^{-1}\).

To pass from the coupling to densities, extend the lattice masses
\(q_j(x)=\mathbb P(S_j=x)\) by zero and put
\(\Delta q_j(x)=q_j(x+2)-q_j(x)\). Direct subtraction of the transition
equations gives \[
 \Delta q_{j+1}(x)=\tfrac12(1+a(x-1)/j)\Delta q_j(x-1)
                +\tfrac12(1-a(x+3)/j)\Delta q_j(x+1).
\] On the support \(-j-3\le x\le j+1\) both coefficients are nonnegative
for \(j\ge13\) and sum to \(1-2a/j\). Iteration gives
\(\|\Delta q_j\|_\infty\le Cj^{-2a}\). Consecutive admissible cells are
of length \(2d_J\), so the unscaled jittered density changes by at most
\(C(|v-w|+d_J)\) between v and w. Average it and the mixture density
over an interval of length \(P^{-3}\). Their interval masses differ by
at most \(CP^{-20}+CP^{-1/2}(P^{-7}+d_J)\) by the coupling and the
mixture bound at the two boundaries. Since \(d_J\le CP^{-40}\),
multiplying the resulting density error by \(\sqrt P\) gives
\(O(P^{-2})\). Finally, after division of the variable by \(\sqrt P\),
the mixture has variance parameter \(1+O(P^{-9/10})\) and random shift
\(Y_k/\sqrt P\) of mean zero and second moment \(O(P^{-9/10})\). A
Taylor estimate in the shift and a first derivative estimate in the
variance, with uniformly bounded normal density derivatives, prove (5).

\section{One comparison controlling the small-time
singularity}\label{one-comparison-controlling-the-small-time-singularity}

Normalize the martingale and space by \[
 M_j=n^{\sigma/2}Y_j,\quad b_j=(n^a d_j)^{-1},\quad
 S_j/L=b_j M_j,\quad b_j=(j/n)^a(1+O(1/j)).
\] The \(b_j\) are increasing. Let \(P_L(t)=\mathbb P(T>nt)\) and
\(E_L(t)=\mathbb P(t^a|S_n/L|<1)\). We claim, with \(\eta=1/10\), \[
 \sqrt B\,|P_L(t)-E_L(t)|\le C t^{-\eta},
 \qquad B^{-3}\le t\le1.                                         \tag{6}
\]

For this estimate set
\(m=\lfloor nt\rfloor,\ r=\lfloor m B^{-20}\rfloor\). The construction
also works for each fixed \(t>1\) with constants depending on t. Thus
\(r=n^{1+o(1)}\) and \[
 0\le B-n^\sigma A_r=\int_0^{\log(n/r)}e^{\sigma v}dv\le B^{o(1)}
\] since \(\log(n/r)=O(\log B)\). By (5) the density h of the jittered
\(M_r\), denoted by \(\widetilde M_r\), obeys
\(\sqrt B\|h\|_\infty\le C\) and \(\sqrt B h(y)\to\phi_0\) whenever
\(y/\sqrt B\to0\). The jitter has radius
\(n^{\sigma/2}d_r=n^{-1/2+o(1)}\).

Use (4) after r up to \(\max(m,n)\), with clock tolerance \(n^{-1/4}\).
The failure probability has order \(O(n^{-3/10+o(1)})\).
The unscaled
deterministic clock horizon is \(n^{o(1)}\). Apply the oscillation bound
with spatial tolerance \(n^{-1/12}\). After multiplying by
\(n^{\sigma/2}=n^{o(1)}\), including the jitter and rescaling Brownian
time, we obtain simultaneously \[
 \begin{aligned}
 \max_{r\le j\le\max(m,n)}|M_j-\widehat M_j|&\le n^{-1/20},\\
 \widehat M_j&=\widetilde M_r+Z(v_j),\quad
 v_j=n^\sigma\sum_{r<i\le j}d_i^2.
 \end{aligned}\tag{7}
\] except with probability \(O(n^{-1/10})\). Here Z is standard Brownian
motion independent of the jitter and initial history. The jitter is used
only in the approximant. Before r the early positions can be replaced by
zero up to \(B^{-3}\) in units of L. Indeed \(b_r\le C B^{-8}\),
\(\mathbb E M_r^2\le CB\), so Doob gives failure probability at most
\(CB^6 b_r^2 B\le CB^{-9}\). Both failure probabilities are negligible
even after multiplication by \(\sqrt B\).

In the approximating model let \(x=\widehat M_m\). For \(r\le j\le m\)
the reversed increments \(Z(v_j)-Z(v_m)\) have the law \(W_{u_j}\) at
clocks \(u_j=v_m-v_j\), with \(u_r=v_m\). Extend W beyond that clock
independently. For \(t\le1\), \(G=Z(v_n)-Z(v_m)\) is independent of W
and the initial value. For every nonnegative measurable test of x, these
increments and G, its expectation is \[
 \int_{\mathbb R}\mathbb E[\,\text{test}(x,W,G)\,h(x+W_{u_r})\,]\,dx. \tag{8}
\] This is the substitution \(\widetilde M_r=x+W_{u_r}\) conditional on
all Brownian increments. It uses deterministic clocks only. In
particular, x and W have not been treated as independent.

Termwise comparison with the power integral gives \(u_j\le C(n/j)^\eta\)
and \(\mathbb E G^2\le Ct^{-\eta}\), since \(|\sigma|<\eta/2\)
eventually. Put \(Z_*=\sup_{u\ge0}|W_u|/(1+u)\), which has finite mean
by Doob's inequality on dyadic intervals. Thus \[
 \max_{r\le j\le m} b_j |W_{u_j}|\le C t^{a-\eta}Z_* .
\] The noiseless set consisting of zero and the \(b_j x\) has both
diameter and radius \(b_m|x|\). Each functional changes by at most twice
the largest displacement. For survival the threshold in units of L is
\(1-1/L\) for cover, 1 for exit. For the endpoint test the modeled
quantity is \(t^a b_n|x+G|\). Using (7) and the early bound,
disagreement away from the exceptions forces \[
 \big||x|-t^{-a}\big|\le C\big[t^{-\eta}(1+Z_*)+|G|\big].           \tag{9}
\] Indeed, divide the first test by \(b_m\asymp t^a\), and the second by
\(t^a b_n\). For unit thresholds the centers differ from \(t^{-a}\) by
\(O(t^{-a}/m)\), including integer rounding of m. For cover the actual
center is \((1-L^{-1})/b_m\), with error \(O(t^{-a}(m^{-1}+L^{-1}))\).
Also \(B^{-3}t^{-a}\le1\), and \(t^{-a}(n^{-1/20}+L^{-1})=o(1)\)
uniformly. The x-length of (9) is at most four times its right side.
Bound the density in (8) by \(C/\sqrt B\) and take expectations to get
(6). This cancellation is what permits moment orders on both sides of
one half.

\section{Fixed times and the two
tails}\label{fixed-times-and-the-two-tails}

For every fixed \(t>0\), \[
 \sqrt B P_L(t)\longrightarrow\phi_0 H_\Phi(t),\qquad
 \sqrt B E_L(t)\longrightarrow2\phi_0 t^{-1/2}.                    \tag{10}
\] The second follows from (5) at n, as \(b_n\to1\) and the jitter of
\(M_n\) has size \(O(1/L)\). For the first, use (7)--(8) at fixed t,
omitting G when unused. The set of interest is
\(\{0\}\cup\{b_j(x+W_{u_j}):r\le j\le m\}\). Its threshold can be
shifted up and down by \(o(1)\) to bound the true probability, at
additive cost \(o(B^{-1/2})\).

For fixed x and almost every W these sets converge in Hausdorff distance
to the defining set of \(F_x\) multiplied by \(\sqrt t\). Indeed, for
\(j/m\ge\epsilon>0\), the clocks \(u_j\) differ uniformly from
\(\log(m/j)\) by \(o(1)\). This follows by summing
\(n^\sigma d_i^2=i^{-1}(n/i)^\sigma(1+O(1/i))\) on this segment. The
weights converge uniformly to \(\sqrt{tj/m}\), and the mesh in \(j/m\)
tends to zero. Use continuity of W on bounded intervals. For
\(j/m<\epsilon\), the bound \(u_j\le C_t(n/j)^\eta\) gives a supremum at
most \(C_t\epsilon^{a-\eta}(|x|+Z_*)\). The limiting tail tends to zero
as well. This proves the assertion, and \(u_r\to\infty\) since each
fixed interval of log time eventually appears.

For a fixed Brownian path with this growth, \(F_x\) is the maximum of
affine functions of x, indexed by pairs of times for the diameter and
signed single times for the radius, including time infinity with value
zero. Maxima are attained by compactness. At positive height every
maximizing affine function has nonzero slope, by strict decrease of
\(e^{-u/2}\) for distinct times, including infinity. Thus at most two x
have any prescribed positive height. Otherwise a maximizing function at
the middle x exceeds the height at an outer x. This is the no-atom
observation of Shmalo\cite[Lemma 3.1]{shmalo}.

The scaled density in (8) tends to \(\phi_0\) for fixed x almost surely
since \(u_r=B^{o(1)}\) as an upper bound and
\(|W_{u_r}|\le Z_*(1+u_r)\). It is uniformly bounded. Each event in the
sandwich forces \(|x|\le C_t\) since the set includes both zero and
\(b_m x\). Dominated convergence proves (10).

For the upper tail the conditional drift of \(S_j^2\) is
\(1+2aS_j^2/j\ge1\) at \(j\ge1\). Until and including T, \(|S_j|\le L\)
under either rule. From any time k on survival, sum the drift up to
\(T\wedge(k+h)\), then increase h to infinity. The conditional mean
remaining time on survival is at most \(L^2\), so each block of \(2n\)
further steps costs at least a factor two in survival probability. From
(10) at \(t=1\), \[
 \sqrt B P_L(t)\le C2^{-\lfloor(t-1)/2\rfloor}\quad(t\ge1).          \tag{11}
\]

Integrate the difference \(P_L(t)-\mathbf1_{t\le1} E_L(t)\) against
\(s t^{s-1}dt\), multiplying by \(\sqrt B\). The result is exactly the
left side of (1) minus its first right-hand term by layer cake. In fact
at fixed \(S_n\) the endpoint test lasts up to
\(\min(1,|S_n/L|^{-1/a})\) on the unit interval. The contribution below
\(B^{-3}\) is at most \(B^{1/2-3s}=o(1)\). Between this cutoff and 1,
(6) supplies an integrable majorant \(Ct^{-7/10}\) since eventually
\(2/5\le s\le3/5\). Beyond 1 use (11). Applying dominated convergence
with (10) proves (1) and absolute convergence of \(R_\Phi\). In
particular, the power of the small-time cutoff is independent of how
close s is to one half.

\section{Eliminating the finite
endpoint}\label{eliminating-the-finite-endpoint}

We give details since a small \emph{relative} density error need not be
negligible at the additive scale in (1). For \(\sigma>0\), the
martingale \(Y_j\) is bounded in second moment at fixed a since
\(A_\infty=1/\sigma\). Thus \(Y_j\to Y_\infty\) almost surely and in
second moment, and \(j^{-a}S_j\) has the same limit. The unscaled
jittered densities in Section 2 satisfy the uniform modulus
\(C(|v-w|+d_j)\). They are uniformly bounded, as averaging over a unit
interval shows. At fixed \(\sigma>0\), rescaling by \(\sqrt{A_j}\) gives
a limiting continuous density \(g_\sigma\) with Lipschitz constant at
most \(C/\sigma\). For precision, interpolate the normalized cell
heights linearly between centers. Their error in supremum is at most
\(C\sqrt{A_j}d_j\), tending to zero, and the interpolants have Lipschitz
constants at most \(C A_j\). Compact convergence on subsequences follows
from equicontinuity and boundedness. Testing against continuous
compactly supported functions identifies every such limit with the
density of \(\sqrt\sigma Y_\infty\) by weak convergence. This also shows
by (5), sending J to infinity at fixed sufficiently small positive
\(\sigma\), that \[
 \|g_\sigma-\phi\|_\infty\le C\sqrt\sigma .
\] The half-open jittered densities are even almost everywhere by
symmetry; the continuous limiting densities are even everywhere.
Uniformly for \(|y|\le1\), \[
 |g_\sigma(y)-g_\sigma(0)|\le C|y|^{1/3}.                           \tag{12}
\] For positive \(\sigma\), use the Lipschitz estimate when
\(|y|\le\sigma^{3/2}\), and the normal comparison otherwise. The normal
case follows directly.

We next claim \[
 \|f_n-g_\sigma\|_\infty=O(B^{-1/40}).                              \tag{13}
\] If \(A\ge B^{1/10}\), use (5) and, for positive \(\sigma\),
\(\sigma\le1/A\). In the other case \(A<B^{1/10}\), necessarily
\(\sigma>0\), and \(n^{-\sigma}=A/B<B^{-9/10}\). Put
\(U=(Y_n+\text{jitter})/\sqrt A\) and \(V=\sqrt\sigma Y_\infty\) on the
same walk. Orthogonality gives \[
 \mathbb E(Y_\infty-Y_n)^2\le C\sum_{i>n} i^{-2a}\le C n^{-\sigma}/\sigma .
\] Since \(\sigma A=1-A/B\), it follows that
\(\mathbb E|U-V|\le C\sqrt{A/B}\). Indeed the normalization change
contributes \(O(A/B)\) and the jitter contributes \(O(d_n/\sqrt A)\).
Average each density against a triangular probability kernel of radius
\(h=B^{-1/8}\), of height \(1/h\) and Lipschitz constant \(h^{-2}\). The
averaged densities differ uniformly by at most \(Ch^{-2}\sqrt{A/B}\).
The smoothing errors are bounded by \(C A h+C\sqrt A d_n\) since
\(1/\sigma\le2A\) here and the jittered cell modulus is as above. This
proves (13).

The function \(q_\nu\) is Lipschitz with constant at most \(\nu\).
Replacing \(S_n/L=b_n n^{\sigma/2}Y_n\) by \(\sqrt B U\) therefore costs
at most \(C(B/n+\sqrt B/L)=o(1)\) after scaling. Then the endpoint term
is \[
 \int_{\mathbb R}q_\nu(x) f_n(x/\sqrt B)\,dx +o(1).
\] Replace \(f_n\) by \(g_\sigma\). On \(|x|\le B\) use (13) and
\(\int_{-B}^{B}q_\nu(x)dx=B^{o(1)}\), since \(\nu\to1\). Outside this
interval each density costs at most \(B^{1/2-\nu}\) by integration. Thus
the replacement has additive error \(o(1)\).

On \(0\le x\le1\) use (12). On \(x>1\) subtract
\(g_\sigma(0)\mathbf1_{x\le\sqrt B}\), then put \(y=x/\sqrt B\).
Extending the resulting integral down to zero costs at most \[
 C B^{(1-\nu)/2}\int_0^{1/\sqrt B} y^{1/3-\nu}\,dy=O(B^{-1/6})
\] for all sufficiently large L. Evenness now gives (3). The integral
defining \(Q_{\sigma,\nu}\) converges to the analogous one at
\(\phi,\nu=1\) by (12) near zero, compact convergence elsewhere and a
tail bounded by \(2R^{-\nu}\) beyond \(R>1\). Substitution \(v=y^2/2\)
gives
\(\phi_0\int_0^\infty(e^{-v}-\mathbf1_{v\le1/2})dv/v=\phi_0(\log 2-\gamma_E)\),
using the constant term of the Gamma function at zero.

Finally \(D_\nu(B)\to\infty\) by integration on arbitrarily long fixed
intervals and \(\nu\to1\). The exact identity
\(e^{-z}=1+(1-\nu)D_\nu(B)\) gives \(e^{-z}=o(D_\nu(B))\). In (3) the
leading term is therefore \(2\phi_0D_\nu(B)=\phi_0\log B(1-e^{-z})/z\),
proving (2) even when z is unbounded.

At \(p=3/4,\ s=1/2\), (3) specializes to \[
 \sqrt{2\log L}\,\mathbb E\sqrt{T/L^2}
 =\phi_0[\log(2\log L)+2+\log2-\gamma_E+R_\Phi]+o(1),
\] consistent with the fixed half-moment formula in Shmalo\cite{shmalo}.
The variable-order assertion is the additional result here.

\section{Strict difference of the stopping
rules}\label{strict-difference-of-the-stopping-rules}

In fact the scaled exit moment exceeds the scaled cover moment in the
limit of their difference by the positive constant \[
 \phi_0(R_{\rm rad}-R_{\rm diam})=
 \phi_0\int_{\mathbb R}\mathbb E\left[\frac1{F_x^{\rm rad}}-\frac1{F_x^{\rm diam}}\right]dx>0.
\] Here the superscripts name the two functionals of the same path.
Tonelli applies to the nonnegative difference of the two survival
indicators. Integrability follows from Section 4. Brownian motion is
almost surely unbounded in both directions, so for every x the defining
set has strictly positive maximum and strictly negative minimum. Its
diameter strictly exceeds its radius.